%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{aimr-frontmatter}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,xcolor,tikz,enumitem}
\usepackage[unicode,hidelinks]{hyperref}
\usetikzlibrary{arrows.meta,positioning}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newcommand{\F}{{\mathbb F_2}}
\newcommand{\wsat}{\operatorname{wsat}}
\newcommand{\G}{\mathcal G}
\newcommand{\U}{\mathcal U}
\newcommand{\bits}[1]{\mathtt{#1}}

\newcommand{\suppfile}[1]{\nolinkurl{#1}}
\PaperTitle{Hamilton-cycle weak saturation in three families of rectangular strips}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{27 October 2026}
\hypersetup{pdftitle={Hamilton-cycle weak saturation in three families of rectangular strips},
pdfauthor={Robert Barritz},pdfsubject={Optimal Hamilton-cycle weak-saturation constructions},
pdfkeywords={grid graphs,Hamilton cycles,weak saturation,path substitution}}
\begin{document}
\PaperTitleBlock
\begin{abstract}
How few starting edges of a rectangular grid suffice to add every remaining
edge, one at a time, with each addition completing a spanning Hamilton cycle?
We give optimal constructions with $rc+3$ starting edges for $8\times n$
grids with $n\ge8$, $R\times11$ grids with even $R\ge12$, and $R\times13$
grids with even $R\ge26$. Each seed is connected and Hamilton-free. Its
ordered Hamilton witnesses form a basis of the full binary Hamilton-cycle
span. The constructions replace cut edges of finite reference cycles by
disjoint spanning paths in repeated strips. Exact graph identities join
the blocks; an explicit path argument closes the remaining boundary at
width eleven. For eight rows, affine inequalities and a parity-lattice
argument cover the whole odd-width schedule. The general span dimensions
are not claimed as new; the contribution is the complete optimal orders
and their witness bases. Finite catalogues, exact checks and supporting
formal proofs accompany the article.
\end{abstract}
\PaperAssuranceStatus{The principal results have established status under
AIM-R v2.6 Accepted~\cite{aimr}, through the combined formal-proof and
exact-certificate routes described in Section~\ref{sec:assurance}.}
\input{introduction.tex}
\input{common.tex}
\input{width13.tex}
\input{width11.tex}
\input{width8.tex}
\input{assurance.tex}
\appendix
\input{finite_data.tex}
\input{atlas_coverage.tex}
\input{fixed_rays.tex}

\end{document}

%% file: introduction.tex
\section{The problem and the constructions}
Let $P_a$ be the path on $a$ vertices and $\G_{r,c}=P_r\square P_c$.
Its vertices are $(i,j)$ with $0\le i<r$ and $0\le j<c$; rows increase
downward and columns to the right. Edges join vertices whose coordinates
differ by one in exactly one position. Write
\[
 N=rc,\qquad M=2rc-r-c,\qquad F=(r-1)(c-1)=M-N+1
\]
for the numbers of vertices, edges and bounded unit faces.

\begin{definition}
A \emph{completing seed} is a spanning subgraph $S$ for which the edges
outside $S$ admit an order $e_1,\ldots,e_q$ with a simple Hamilton
cycle $C_i$ for each $i$, satisfying
\[
 e_i\in E(C_i),\qquad
 E(C_i)\setminus\bigl(E(S)\cup\{e_1,\ldots,e_{i-1}\}\bigr)=\{e_i\}.
 \tag{1}\label{eq:legal}
\]
We call $C_i$ a \emph{witness} and write
$H(r,c)=\wsat(\G_{r,c},C_{rc})$ for the minimum seed size.
\end{definition}

This minimum is over all completing seeds. Connectivity and initial
Hamilton-freeness are properties of our constructions, rather than
restrictions on competing seeds. Cycles are ordinary cycles; extra
edges in the available graph besides the witness cycle are allowed. Let
$\U(r,c)\subseteq\F^{E(\G_{r,c})}$ be the linear span of all Hamilton
cycle edge indicators.

In fact, completing seeds are automatically connected: if an addition is
needed, its first witness minus the new edge is a spanning path already
in the seed; otherwise the seed is the full grid. A cardinality-minimum
completing seed is Hamilton-free. If it contained a Hamilton cycle,
remove one edge of that cycle, restore it first using the cycle, and
then follow the original order, contradicting minimality.

\begin{theorem}\label{thm:main}
The following equalities hold:
\[
\begin{array}{c|c|c}
\text{grid and range}&H(r,c)&\dim_\F\U(r,c)\\\hline
8\times n,\ n\ge8&8n+3&7n-11\\
R\times11,\ R\ge12\text{ even}&11R+3&10R-14\\
R\times13,\ R\ge26\text{ even}&13R+3&12R-16.
\end{array}
\]
Each minimum is attained by a connected Hamilton-free seed. The witnesses
of its complete chronological order form a basis of the full space
$\U(r,c)$.
\end{theorem}

The even-width branch of the first row follows from the author's
even-grid theorem \cite[Theorem~1.1]{even}. The part used here is:
\[
\begin{gathered}
 r,c\text{ even},\quad \min(r,c)\ge4
 \quad\Longrightarrow\quad H(r,c)=rc+3,\\
 \dim_\F\U(r,c)=(r-1)(c-1)-4.
\end{gathered}
\]
That theorem supplies a connected, initially Hamilton-free attaining seed
and a complete order whose chronological witnesses form a basis. Taking
$r=8$ and $c=n$ gives exactly the even branch used here. This is a cited
previous result, rather than a consequence of the odd-width atlas. The odd eight-row and the eleven-
and thirteen-column constructions are developed here. Transposition
carries an order to the isomorphic grid with dimensions interchanged.
The lower limits $n\ge8$, $R\ge12$ and $R\ge26$ are not claimed
to be least thresholds.

Morrison, Noel and Scott \cite{mns} studied weak saturation of cycles in
grids, alongside cubes and subgrids. Here the target changes with the
host: it must visit every vertex. This separates the problem from the
proper-cycle tree-seed theorem \cite{proper}, where the cycle is shorter
than the vertex count. The earlier two-parameter Hamilton construction
\cite{twoparam} has even height at least 26 and odd width at least 15.
The fixed odd widths eleven and thirteen lie outside that range.

The Hamilton-span dimensions also have a prior signed-graph interpretation.
Yan's Theorem~2.9 \cite{yan} characterizes signings with constant sign
on all Hamilton cycles of a rectangular grid when one side is even and
both exceed three. Its linear-algebraic consequence gives dimension
$(r-1)(c-1)-4$ on our domains. We do not claim a new general dimension
formula. Below we prove the needed upper bound directly; the matching
lower bound comes from the \emph{specific ordered witnesses} in our
optimal constructions.

\paragraph{Proof structure.}
Section~\ref{sec:lower} explains the common lower bound and basis
argument. Section~\ref{sec:substitution} gives the path replacement.
Width thirteen, in Section~\ref{sec:13}, is the simplest complete example:
four exact local graph identities turn finite references into an order
at every height. Width eleven, in Section~\ref{sec:11}, needs activation,
a moving unfinished boundary, and an explicit final boundary path.
Seven finite orders cover the even heights from 12 through 24; the
strip construction covers every even height from 26 onward.
Section~\ref{sec:8} gives the eight-row schedule and its unbounded
coverage proof. Appendix~\ref{app:data} specifies the finite objects
and predicates, with a decoded catalogue in the accompanying
\suppfile{FIXED_STRIP_HAMILTON_PUBLIC_SUPPORT_V2.zip}. The finite data
are inspectable parts of the proof, not a substitute for its general
arguments. Routine execution details belong in the support report.

%% file: common.tex
\section{The lower bound and an ordered witness basis}\label{sec:lower}
The boundaries of bounded faces form a basis of the binary cycle space.
Indeed they are independent: a nonempty finite set of faces has an edge
on the outer boundary of its union. Their number is $M-N+1$. Thus every
even edge set has unique face coordinates $x_f\in\F$; for a simple
cycle they indicate the faces inside it.

\begin{lemma}\label{lem:constraints}
For $r,c\ge4$ and even $rc$, $\dim\U(r,c)\le F-4$.
\end{lemma}
\begin{proof}
A Hamilton cycle uses both edges at every corner, so the four corner
faces are inside it. Its area is $N/2-1$: if $A$ faces and $I$ internal
edges lie inside, no grid vertex is strictly inside because every
vertex is on the cycle. Euler's formula gives $A-I=1$, and incidence
counting gives $4A=N+2I$. Put $\epsilon=(N/2-1)\bmod2$. Every Hamilton
indicator therefore satisfies
\[
\begin{split}
 x_{\rm NW}+x_{\rm NE}&=x_{\rm NW}+x_{\rm SW}
 =x_{\rm NW}+x_{\rm SE}=0,\\
 \sum_f x_f+\epsilon x_{\rm NW}&=0.
\end{split}\tag{2}\label{eq:four}
\]
The three corner differences are independent. The last equation has
coefficient one on a noncorner face, where the other three have zero.
Hence the four homogeneous constraints are independent.
\end{proof}

\begin{lemma}\label{lem:triangular}
The witnesses of a legal addition order are linearly independent.
Consequently $H(r,c)\ge rc+3$ on the preceding domain. An order of
$F-4$ additions has a witness basis of the full space $\U(r,c)$.
\end{lemma}
\begin{proof}
An earlier witness cannot use a later target. On the ordered target
coordinates the witness matrix is triangular with diagonal one.
Thus $q\le\dim\U(r,c)\le F-4$, and the seed has
$M-q\ge M-F+4=N+3$ edges. At equality, those same $F-4$ witnesses
attain the span bound and form a basis.
\end{proof}
This lower bound applies to every competing completing seed. Conversely,
rank alone supplies no legal addition: condition~\eqref{eq:legal} must
still hold in each actual chronological graph.

\section{Replacing cut edges by spanning paths}\label{sec:substitution}
Write $h(i,j)=\{(i,j),(i,j+1)\}$ and
$v(i,j)=\{(i,j),(i+1,j)\}$. Suppose a Hamilton cycle crosses the cut
between rows $t$ and $t+1$ at columns $K$, its \emph{port set}.
Insert two rows at that cut. Choose disjoint paths covering all new
vertices, with one path from upper column $c$ to lower column $c$ for
each $c\in K$, and join their ends to the retained cycle.

\begin{lemma}[Path substitution]\label{lem:substitute}
The result is one spanning Hamilton cycle. Any number of copies may be
inserted. More precisely, let $(W,e,C)$ be a legal reference addition,
so $E(C)\setminus E(W)=\{e\}$, and suppose $e$ does not cross a cut.
Let $\tau$ translate the retained vertices after insertion, let $K_E$ be
all edges of $W$ crossing the cuts, and let $B$ contain the inserted path and attachment
edges. If the actual enlarged graph $G'$ satisfies
\[
 \tau(E(W)\setminus K_E)\cup B\subseteq E(G'),
 \qquad \tau(e)\notin E(G'),
\]
then the substituted cycle is a legal witness for $\tau(e)$ in $G'$.
The same assertion holds at successive cuts, with these conditions
checked after each insertion.
\end{lemma}
\begin{proof}
Each cut edge is replaced by a path with the same exterior ends.
Replacement interiors are disjoint and partition the new vertices.
Contracting the paths recovers the old cycle, proving connectedness
as well as degree two. Iterate for any number of copies, including
zero. The containment hypothesis places every retained nontarget edge
and every new path edge in $G'$. The translated target is an edge of
the substituted cycle and is absent from $G'$ by the separate hypothesis.
It therefore is the sole missing cycle edge. It remains one edge because
it does not cross the cut. No equality of $G'$ with the lifted reference
graph is needed.
\end{proof}
For two cuts $t<u$, insert $a$ pairs at $t$ and then $b$ at $u+2a$.
The second port set and target must be tracked after the first
insertion. Equality of enlarged seeds alone would not prove that
translated nonseed witness edges were available.
Since the first inserted rows lie strictly above the second translated
cut, that cut's old crossing edges and ports are simply translated;
its local replacement can then be applied independently.

\subsection{Exact graph words}
A fixed-width graph is recorded by the word of pairs $(H_i,V_i)$:
bit $j$ of $H_i$ records $h(i,j)$, and bit $j$ of $V_i$ records
$v(i,j)$. The final $V_i$ is zero. This describes every edge. Hexadecimal
is simply compact set notation; at width thirteen, for example,
$\bits{3f8}$ denotes horizontal positions $3,4,\ldots,9$.
Cut $t$ is between rows $t$ and $t+1$; a core between cuts $t<u$
occupies rows $t+1,\ldots,u$, including both endpoints of that range.
Let $E_T(W,t,a)$ insert $a$ copies of a two-row word $T$ after row $t$.
The old cut mask must equal the strip's attachment mask; old lower
rows shift by $2a$. Juxtaposition denotes word concatenation.

\begin{lemma}[Repeated block]\label{lem:word}
Suppose a finite block changes $pPs$ to $pQs$ and its witnesses lift
through $a$ copies of $X$ above the core and $b$ copies of $Y$ below.
If $QY=XP$, then for $b\ge1$ the block changes
\[
 pX^aPY^bs\quad\hbox{to}\quad pX^{a+1}PY^{b-1}s.
 \tag{3}\label{eq:pump}
\]
If $XQ=PY$, the corresponding transition for $a\ge1$ is
$(a,b)\mapsto(a-1,b+1)$.
\end{lemma}
\begin{proof}
The first final word is $pX^aQY^bs=pX^a(QY)Y^{b-1}s
=pX^{a+1}PY^{b-1}s$; the reverse case uses $XQ=PY$.
Legality comes from path substitution and availability, separately
from this word equality.
\end{proof}

%% file: width13.tex
\section{Thirteen columns: four local transitions}\label{sec:13}
Let $G_i$, $0\le i\le296$, be the reference graphs of the listed complete
$26\times13$ reference order. Record $i$ gives the addition from $G_i$
to $G_{i+1}$. A $28$-row reference supplies only its seed, its first
87 targets, and witnesses 87 and 88. Write $J_0,J_{87},J_{89}$ for
those three graphs. Unused witnesses of that second reference are not
premises. The edge data, targets and cycles have the precise encoding
and predicates in Appendix~\ref{app:data}.

\subsection{Three path covers and five available strips}
The required port sets are
\[
 A=\{0,1,2,3,11,12\},\quad B=\{0,1,9,10,11,12\},\quad
 C=\{0,1,6,7,11,12\}.
\]
Each two-row cover has the same horizontal mask in both rows:
\[
\begin{array}{c|cc}
\text{ports}&\text{horizontal mask}&\text{internal vertical mask}\\\hline
A&\bits{3f8}&\bits{1c07}\\B&\bits{1fc}&\bits{1c07}\\
C&\bits{73c}&\bits{1187}.
\end{array}\tag{4}\label{eq:13routes}
\]
For $A$, columns $0,1,2,11,12$ are straight vertical paths. The remaining
path starts in the upper row at column 3, runs to column 10, turns
vertically and returns in the lower row to column 3. For $B$, straight
paths are at $0,1,10,11,12$; its U-path starts at column 9 and turns at
2. For $C$, straight paths are at $0,1,7,12$, and the two U-paths start
at 6 and 11 and turn at 2 and 8. These descriptions partition all 26
vertices into six disjoint same-column paths.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.38cm,y=.65cm,line cap=round]
\foreach \y/\name in {0/A,-2/B,-4/C}{
 \foreach \r in {0,1}{\foreach \c in {0,...,12}{\fill (\c,\y-\r) circle(1.2pt);}}
 \node[left]at(-.4,\y-.5){$\name$};}
\foreach \c in {0,1,2,11,12}{\draw[thick](\c,0)--(\c,-1);}
\draw[very thick](3,0)--(10,0)--(10,-1)--(3,-1);
\foreach \c in {0,1,10,11,12}{\draw[thick](\c,-2)--(\c,-3);}
\draw[very thick](9,-2)--(2,-2)--(2,-3)--(9,-3);
\foreach \c in {0,1,7,12}{\draw[thick](\c,-4)--(\c,-5);}
\draw[very thick](6,-4)--(2,-4)--(2,-5)--(6,-5);
\draw[very thick](11,-4)--(8,-4)--(8,-5)--(11,-5);
\foreach \c in {0,...,12}{\node[above,font=\scriptsize]at(\c,.1){\c};}
\end{tikzpicture}
\caption{The $A$, $B$ and $C$ covers. Every dot is a new vertex. Each
U-path connects upper and lower terminals in the same port column;
attachment edges to the exterior are not shown.}
\end{figure}

The available strip may contain more edges than the chosen cover. Use
five two-row words, with the top and bottom attachment mask shown:
\[
\begin{array}{c|cc|c}
 &\text{first row }H/V&\text{second row }H/V&\text{attachments}\\\hline
Z&\bits{3f8}/\bits{1c07}&\bits{3f8}/\bits{180f}&\bits{180f}\\
U&\bits{3fa}/\bits{1c07}&\bits{3fa}/\bits{180f}&\bits{180f}\\
D&\bits{7fe}/\bits{1fff}&\bits{7fe}/\bits{1fff}&\bits{1fff}\\
L&\bits{7ff}/\bits{1fff}&\bits{7ff}/\bits{1fff}&\bits{1fff}\\
T&\bits{fff}/\bits{1fff}&\bits{fff}/\bits{1fff}&\bits{1fff}.
\end{array}\tag{5}\label{eq:13words}
\]
Here $Z$ is seeded, $U$ additionally has both $h(i,1)$ edges, $D$ lacks
only its two outer horizontal positions per row, $L$ lacks only the
rightmost horizontal position, and $T$ is full. The $A$ cover lies in
$Z,U$; the $B,C$ covers lie in $D,L,T$. Thus their internal paths and
required attachments are available in the indicated words.

\subsection{Finite identities joining the blocks}
Put $d=(\bits{7fe},\bits{1fff})$, $\ell=(\bits{7ff},\bits{1fff})$,
$f=(\bits{fff},\bits{1fff})$ and $p=(\bits{7fa},\bits{180f})$.
Thus $D=dd$, $L=\ell\ell$, $T=ff$.
\begin{lemma}[Exact reference cores]\label{lem:13cores}
For each row of Table~\ref{tab:13identities}, the graph before its listed
records has exactly the core $P$ on the displayed row range, and the graph
after those records has exactly $Q$ on that same range. Every row outside
the range is identical in the before and after graph.
\end{lemma}
These are finite equalities of actual reference edge sets, obtained by
decoding the listed before/after words. For example, rows $18$--$21$ of
$G_{200}$ are $dpU$, those of $G_{218}$ are $dddp$, and all other rows agree.
Appendix~\ref{app:data} specifies the exact finite comparison. The last
column below then follows by concatenation; it is not the finite premise.
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tabular}{llllll}\toprule
records&cuts&core rows&before $P$&after $Q$&identity\\\midrule
$J:87,88$&$19,23$&$20$--$23$&$UZ$&$UU$&$QZ=UP$\\
$G:200\text{--}217$&$17,21$&$18$--$21$&$dpU$&$dddp$&$QU=DP$\\
$G:262,263$&$15,19$&$16$--$19$&$ddd\ell$&$d\ell\ell\ell$&$DQ=PL$\\
$G:282,283$&$15,19$&$16$--$19$&$f\ell\ell\ell$&$fff\ell$&$QL=TP$\\\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:13identities}\par\smallskip
{\small Table \thetable: The four width-thirteen transitions. Juxtaposition
concatenates the single rows or two-row words defined above.}
\end{minipage}\end{center}
For example, $(dddp)U=(dd)(dpU)$. The interior block completes two
more rows except for their two outer horizontal edges and moves the
unfinished boundary down by two. Its 18 additions use their actual
reference order. Later sweeps restore the left and right edges.

Three bridges connect the reference heights:
\[
 J_0=E_Z(G_0,21,1),\quad J_{87}=E_Z(G_{87},21,1),\quad
 J_{89}=E_U(G_{87},19,1).\tag{6}\label{eq:13bridges}
\]
The $J_0$ equality identifies the second reference seed with one inserted
seed strip. The other two equalities join stage 2 to its neighbouring stages.
There are six insertion-cut relocations, valid for every copy count:
\[
\begin{array}{c|c|c}
\text{graph}&\text{strip}&\text{equivalent cuts}\\\hline
J_{87}&Z&21,23\\G_{89}&U&19,21\\G_{262}&D&15,17\\
G_{274},G_{282}&L&17,19\\G_{290}&T&15,17.
\end{array}\tag{7}\label{eq:13relocate}
\]
In each case the intervening two rows are exactly the strip being
inserted, with the same attachments, so its powers commute past that
existing copy. This is not a permission to move arbitrary witnesses
between cuts.

\subsection{The complete order at every height}
Write $R=26+2k$ and start from $E_Z(G_0,21,k)$. In
Table~\ref{tab:13schedule}, $(t,X,a;u,Y,b)$ means $a$ copies of $X$ at
original cut $t$, followed by $b$ of $Y$ at translated cut $u+2a$.
The actual witness port set determines which cover to use.
\begin{table}[p]
\centering\small
\begin{tabular}{clllr}\toprule
stage&records&insertions&loop&count\\\midrule
1&$G:0\text{--}86$&$(21,Z,k)$&&87\\
2&$J:87,88$&$(19,U,a;23,Z,k-1-a)$&$a=0,\ldots,k-1$&$2k$\\
3&$G:87,88$&$(19,U,k)$&&2\\
4&$G:89\text{--}199$&$(21,U,k)$&&111\\
5&$G:200\text{--}217$&$(17,D,a;21,U,k-a)$&$a=0,\ldots,k$&$18(k+1)$\\
6&$G:218\text{--}261$&$(17,D,k)$&&44\\
7&$G:262,263$&$(15,D,a;19,L,k-a)$&$a=k,\ldots,0$&$2(k+1)$\\
8&$G:264\text{--}273$&$(19,L,k)$&&10\\
9&$G:274\text{--}281$&$(17,L,k)$&&8\\
10&$G:282,283$&$(15,T,a;19,L,k-a)$&$a=0,\ldots,k$&$2(k+1)$\\
11&$G:284\text{--}289$&$(15,T,k)$&&6\\
12&$G:290\text{--}295$&$(17,T,k)$&&6\\\bottomrule
\end{tabular}
\caption{The complete width-thirteen schedule. Stage 2 is empty at
$k=0$; the other three loops have one iteration at that boundary.}
\label{tab:13schedule}
\medskip
\begin{tabular}{lll}\toprule
reference records&cut/available strip&ports\\\midrule
$G:0\text{--}86$&$21/Z$&$A$\\
$J:87,88$&$19/U,23/Z$&$A,A$\\
$G:87,88$&$19/U$&$A$\\
$G:89\text{--}199$&$21/U$&$A$\\
$G:200\text{--}217$&$17/D,21/U$&$B,A$\\
$G:218\text{--}261$&$17/D$&$B$\\
$G:262,263$&$15/D,19/L$&$B,C$\\
$G:264\text{--}273$&$19/L$&$C$\\
$G:274\text{--}281$&$17/L$&$B$\\
$G:282,283$&$15/T,19/L$&$B,C$\\
$G:284\text{--}289$&$15/T$&$B$\\
$G:290\text{--}295$&$17/T$&$B$\\\bottomrule
\end{tabular}
\caption{Every port interface used in the schedule: 298 source
witnesses and 322 cut uses.}
\label{tab:13ports}
\medskip
\begin{minipage}{\linewidth}\normalsize
\paragraph{Worked extension to $28\times13$.}
For $k=1$ the stage counts are
$87,2,2,111,36,44,4,10,8,4,6,6$, totaling 320. The seed has 367 edges
and the host 687. Stage 5 has two 18-addition iterations. Stage 7 uses
$(a,b)=(1,0),(0,1)$, restoring the left boundary from below, while
stage 10 restores the right boundary from above. Each inserted pair
accounts for two early activations, eighteen interior additions, two
left-boundary additions and two right-boundary additions. Thus the
increase of 24 additions leaves neither boundary unaccounted for.
\end{minipage}
\end{table}

\begin{proposition}\label{prop:13order}
Table~\ref{tab:13schedule} is a complete legal order for every $k\ge0$.
\end{proposition}
\begin{proof}
Every reference witness is legal in its finite reference graph. Its
target avoids the cuts, its ports are exactly Table~\ref{tab:13ports},
and the selected cover is contained in the corresponding available
strip. Lemma~\ref{lem:substitute} gives legality after insertion.
The remaining task is to identify the actual graph between blocks.

Stage 1 ends at $E_Z(G_{87},21,k)$. If $k>0$, the second bridge
initializes stage 2 with $k-1$ additional copies; the $J_{87}$
relocation moves their cut from 21 to 23. The first identity in
Table~\ref{tab:13identities} changes one $Z$ pair to $U$ at each step.
Its last iteration and the third bridge give $E_U(G_{87},19,k)$.
This is also the input to stage 3 when $k=0$. Stage 3 followed by
relocation gives $E_U(G_{89},21,k)$, so stage 4 ends at
$E_U(G_{200},21,k)$.

Use $QU=DP$ in stage 5. Lemma~\ref{lem:word} joins successive
iterations, ending at $E_D(G_{218},17,k)$. Stage 6 reaches
$E_D(G_{262},17,k)$, and relocation to cut 15 initializes stage 7.
Its reverse identity $DQ=PL$ ends at $E_L(G_{264},19,k)$.

Stage 8 reaches $E_L(G_{274},19,k)$; relocate to cut 17 for stage 9.
The resulting $E_L(G_{282},17,k)$ relocates back to cut 19 for stage 10.
The identity $QL=TP$ joins that loop, ending at $E_T(G_{284},15,k)$.
Stage 11 gives $E_T(G_{290},15,k)$; its relocation initializes stage 12.
The final graph is $E_T(G_{296},17,k)$, the full grid.

All equalities concern the actual edge sets. They cover the first and
last iterations and zero copies. The stage counts sum to
$296+24k=12R-16$.
\end{proof}
The finite seed has 341 edges, is connected, and has a degree-one corner.
Inserting a seed strip replaces six edges by six spanning paths on 26
new vertices, increasing the count by 26. It preserves connectivity
and leaves the corner untouched. Thus the enlarged seed has
$341+26k=13R+3$ edges and is Hamilton-free. Section~\ref{sec:lower}
gives the matching minimum and basis conclusion.

%% file: width11.tex
\section{Eleven columns: activation and boundary closure}\label{sec:11}
We first construct the orders for even $R\ge26$; the finite heights
$12,14,16,18,20,22,24$ are handled at the end of this section.
The width-eleven seed strip $I$ has straight paths at columns $0,1,2,9,10$
and a U-path on columns $3,\ldots,8$ with terminals at 3. Its ports are
$A_{11}=\{0,1,2,3,9,10\}$, and its word is
\[
 I=((\bits{0f8},\bits{707}),(\bits{0f8},\bits{60f})).
\]
After both $h(i,1)$ edges have been restored the strip is
$I^+=((\bits{0fa},\bits{707}),(\bits{0fa},\bits{60f}))$.
Both contain the original identity cover. A completed strip has all
edges except its two $h(i,0)$ edges; write
\[
 D_{11}=((\bits{3fe},\bits{7ff}),(\bits{3fe},\bits{7ff})).
 \tag{8}\label{eq:11strip}
\]
Its upper and lower attachments contain every vertical edge.
The seed comes from the listed $20\times11$ seed by inserting
$(R-20)/2$ copies of $I$ at cut 15. Each pair increases its edge count
by 22. The finite seed has 223 edges, is connected and has a degree-one
corner. Hence the taller seed has $11R+3$ edges, remains connected,
and is Hamilton-free.

\subsection{The starting prefix and actual availability}
The finite catalogue defines ordered reference records, each giving a
before graph, target, Hamilton witness, after graph and insertion cuts.
We describe the complete prefix and why it extends to all heights;
it is not assumed as an unexplained partial-saturation theorem.

Put $R=22+2q$. First lift the ordered 87-entry $20$-row prefix through
$q+1$ seed strips at cut 15. Its terminal word has a fixed 16-row upper
part, $q+1$ seed strips, and a four-row lower cap. The $22$-row
references C0 and C1 then activate successive pairs, restoring
\[
 h(16+2a,1),\quad h(17+2a,1),\qquad a=0,\ldots,q.
\]
For iteration $a$, insert $a$ pairs at cut 13 and $q-a$ at translated
cut 17. If $P$ is the fixed 14-row upper word and $C$ the lower cap,
the actual states are
\[
\begin{split}
 P(I^+)^{a+1}I^{b+1}C
 &\longrightarrow P(I^+)^{a+1}I^{\rm half}I^bC\\
 &\longrightarrow P(I^+)^{a+2}I^bC,\qquad b=q-a.
\end{split}\tag{9}\label{eq:11activation}
\]
Here $I^{\rm half}$ has just the upper $h(i,1)$ edge restored.
The words $P,C$ belong to the actual state, not to each reference graph.
The finite premise is row-wise containment: after the stated base-height
alignments, each listed reference before-word is contained in the
corresponding actual before-word, in both horizontal and vertical masks.
It need not equal that word. For example, C0 has rows 14--15
$\bits{0f8}/\bits{707},\bits{0fa}/\bits{609}$, both contained in
the state's $I^+$ there. These comparisons include C0, C1, C2, Old81,
C3 and all 45 tail records at their respective stages. Adding repeated
band rows preserves containment because their reference cover is $I$
and the actual row pairs are $I$ or $I^+\supseteq I$. The target is
absent at its stated row and column; this is checked separately from
containment.

Three further references restore $h(R-4,1)$, $h(R-3,1)$ and $v(9,5)$.
They are, in this order, the $22$-row record C2 padded at cut 13 with
$q$ seed pairs, the $20$-row record Old81 padded at cut 15 with $q+1$
pairs, and the $22$-row record C3 padded at cut 17 with $q$ pairs.
Old81 is a separately listed $20$-row carrier record, named after an
earlier order; it is not B081 of the 87-entry prefix. In particular
Old81 restores $h(17,1)$ before translation, whereas B081 restores $v(8,5)$.
Finally apply the ordered 45-entry $22$-row catalogue, padding at cut 15
or 17 as specified in its record. Each target lies at rows at most 15,
and each reference graph has the active pair $I^+$ in rows 16--17.
Inserting $q$ seed pairs at either cut gives a graph contained in the
common graph obtained by inserting $q$ active pairs at cut 17: move
copies past the existing active pair and use $I\subseteq I^+$. Targets
above the band remain fixed and absent. Each finite one-edge update
therefore changes exactly the corresponding bit of that common graph.

The catalogue supplies the precise fixed words $P,C$, all reference
cycles and the ordered patches used here. Appendix~\ref{app:data}
states their finite predicates. The word comparisons just explained
make those finite premises sufficient at arbitrary $q$; equality of
the enlarged seeds alone would not. The total prefix length is
\[
 87+2(q+1)+3+45=R+115.\tag{10}\label{eq:prefixcount}
\]

\subsection{A sixteen-addition block with a moving unfinished boundary}
Now write $R=26+2k$. After the prefix apply two exceptional
sixteen-entry blocks and then $k+1$ applications of a fixed $26$-row
block. The exceptional local orders are separately listed; they must
not be replaced by arbitrary permutations of their common target set.
The first uses the 22-row block beginning at row 16, with $k+2$
copies at cut 17; the second uses the 24-row block beginning at row 18,
with $k+1$ copies at cut 19. Witnesses lift through the cover $I$;
the actual padding strips are $I^+\supseteq I$.

Write $B_0,T_0$ for the initial and terminal words of the first
exceptional block, $B_1,T_1$ for those of the second, and $B,T$ for
those of the regular block. Let $B_S$ start the fixed suffix. The exact
finite joins, including the entire words outside the inserted rows, are
\[
 E_{I^+}(T_0,17,1)=B_1,\qquad
 E_{I^+}(T_1,19,1)=B,\qquad T=B_S.\tag{10a}\label{eq:11joins}
\]
In the first identity, rows 18--19 inserted into $T_0$ are exactly
$I^+$; in the second they are rows 20--21. Concatenating further
copies of that same word gives
\[
\begin{split}
 E_{I^+}(T_0,17,k+2)&=E_{I^+}(B_1,19,k+1),\\
 E_{I^+}(T_1,19,k+1)&=E_{I^+}(B,21,k).
\end{split}
\]
Thus the two exceptional blocks join the regular block for every
$k\ge0$, including zero. The regular block's terminal also joins the
suffix by the third finite identity.

For a pending pair beginning at row $s$, the common target set is
\[
\begin{split}
 &h(s,2),\quad v(s-1,c)\ (4\le c\le8),\quad h(s,8),\quad h(s-1,9),\\
 &h(s+1,8),\quad v(s,7),\quad h(s,9),\quad
 v(s,c)\ (3\le c\le6),\quad h(s+1,2).
\end{split}\tag{11}\label{eq:16targets}
\]
The ordered block, rather than the order of this grouped set, is used.
The exact three-row graph transition is
\[
\begin{array}{c|cc}
\text{row}&\text{before }H/V&\text{after }H/V\\\hline
s-1&\bits{1fe}/\bits{60f}&\bits{3fe}/\bits{7ff}\\
s&\bits{0fa}/\bits{707}&\bits{3fe}/\bits{7ff}\\
s+1&\bits{0fa}/\bits{60f}&\bits{1fe}/\bits{60f}.
\end{array}\tag{12}\label{eq:11frontier}
\]
The block finishes the preceding pair, leaving its own lower boundary
unfinished. In particular its new pair does not yet have all the
attachments supplied by the \emph{next} block.

For an exact word identity set
$d=(\bits{3fe},\bits{7ff})$, $f=(\bits{1fe},\bits{60f})$,
$a_0=(\bits{0fa},\bits{707})$, $a_1=(\bits{0fa},\bits{60f})$.
In the regular $26$-row reference, the graph before its sixteen records
has rows $18$--$21$ exactly $P_0=dfa_0a_1$, and its graph after those
records has those rows exactly $Q_0=dddf$. All other rows agree.
This is the finite premise checked from the reference words. Consequently
\[
 Q_0(a_0a_1)=(dd)P_0.\tag{13}\label{eq:11identity}
\]
This is Lemma~\ref{lem:word} with upper strip $D_{11}$ and lower strip
$I^+$. In regular iteration $j$, use $j$ completed pairs above the
reference and $k-j$ active pairs below, for $j=0,\ldots,k$.

The incoming reference cut is 17. Its ten distinct port sets and
same-column covers are displayed below. The columns $H_0,H_1$ specify
the horizontal masks in the upper and lower inserted rows; $V$ specifies
the internal vertical mask. The external attachments use exactly the
port columns. Each decoded graph is a disjoint path cover of all 22
new vertices, with the upper and lower endpoint of each path in the
same port column. Every mask is contained in $D_{11}$.
\[
\begin{array}{c|ccc}
\text{ports}&H_0&H_1&V\\\hline
\{0,1,2,3,4,7,9,10\}&\bits{0b0}&\bits{0b0}&\bits{74f}\\
\{0,1,2,3,6,7\}&\bits{398}&\bits{398}&\bits{467}\\
\{0,1,2,3,7,8\}&\bits{338}&\bits{338}&\bits{4c7}\\
\{0,1,2,3,7,8,9,10\}&\bits{038}&\bits{038}&\bits{7c7}\\
\{0,1,2,3,9,10\}&\bits{0f8}&\bits{0f8}&\bits{707}\\
\{0,1,3,4,5,6,7,8\}&\bits{302}&\bits{302}&\bits{4fd}\\
\{0,1,3,4,7,10\}&\bits{1b2}&\bits{1b2}&\bits{64d}\\
\{0,1,3,4,9,10\}&\bits{0f2}&\bits{0f2}&\bits{70d}\\
\{0,1,3,6,7,8\}&\bits{31a}&\bits{31a}&\bits{4e5}\\
\{0,3,7,8\}&\bits{376}&\bits{376}&\bits{413}\\
\end{array}\tag{13a}\label{eq:11covers}
\]
The outgoing cut is
21 and has ports $A_{11}$, whose cover in $I$ is also available in
$I^+$. Each old source graph is contained in the actual current graph;
extra lower-band $h(i,1)$ edges cause no problem for an ordinary-cycle
witness. Target absence and the one-bit patch are separate predicates.
The exceptional blocks have their own checked interfaces and give the
same boundary word. Equation~\eqref{eq:11identity} then joins all
regular iterations at their actual graphs, including $j=0,k$ and $k=0$.

The prefix and blocks give
\[
 (R+115)+32+16(k+1)=9R-45\tag{14}\label{eq:phase1}
\]
legal additions. Their final graph is exactly the reference $26$-row
terminal graph with $k$ copies of $D_{11}$ inserted at cut 17.

\subsection{A fixed suffix and the remaining left boundary}
A further 37 successive reference witnesses have 31 distinct port sets
at cut 17. Each has an explicit same-column cover in $D_{11}$; no target
crosses the cut. Lift each through $k$ copies of its cover. Old available
edges move injectively, inserted paths are present, and earlier suffix
targets remain available. The terminal graph is the full host except
\[
 h(t,0),\qquad 1\le t\le R-6.\tag{15}\label{eq:seam}
\]
This is an exact edge-set identity. At height 26 the omissions are
precisely left-boundary rows 1--20. Insertion at cut 17 translates old
omissions below the cut by $2k$ and contributes exactly the two left
edges absent in each new completed pair. Their union is rows
1--$(20+2k)$, with no other omissions.

\begin{lemma}[Descending left-boundary closure]\label{lem:seam}
Let $R\ge8$ be even. An $R\times11$ grid missing just
\eqref{eq:seam} is completed by restoring those edges in decreasing
order of $t$, each with a Hamilton witness.
\end{lemma}
\begin{proof}
Set $n=10$ and use the right-hand $R\times n$ rectangle. We need
a path from its top-left to bottom-left corner omitting just
$(t,0),(t+1,0)$ in local right-rectangle coordinates. Take the row
serpentine, even rows left to right and odd rows right to left.
For odd $t$ the two omitted vertices are consecutive. Delete them and
join their outside neighbours $(t,1),(t+1,1)$ by a vertical edge.

For even $t\ge2$, replace rows $t-2,\ldots,t+3$ by the following
six-row path. The three lists are concatenated, with the indicated
ascending or descending column ranges:
\begin{align*}
\text{upper: }& (0,0),(1,0),(1,1),(0,1),
 (0,j)_{j=2}^{n-1},(1,j)_{j=n-1}^{2};\\
\text{middle: }& (2,2),(2,1),(3,1),(3,2),(3,3),(2,3),\\[-2pt]
 & (2,j)_{j=4}^{n-1},(3,j)_{j=n-1}^{4};\\
\text{lower: }& (4,j)_{j=4}^{n-1},(5,j)_{j=n-1}^{4},\\[-2pt]
 & (5,3),(4,3),(4,2),(5,2),(5,1),(4,1),(4,0),(5,0).
\end{align*}
The joining edges are $(1,2)(2,2)$ and $(3,4)(4,4)$. Every vertex
appears once except $(2,0),(3,0)$; endpoints are $(0,0),(5,0)$.
The bounds on $t$ put the translated band
inside the rectangle and align it with the exterior serpentine.

In global coordinates, traverse the left column down to $(t,0)$,
cross the target to $(t,1)$, go to $(t+1,1)$, and cross $h(t+1,0)$
back to the left column. Continue down it, cross the bottom horizontal
edge, follow the punctured right path in reverse, and cross the top
horizontal edge. The result is simple and spanning. Its only horizontal
edges touching column zero are at rows $0,t,t+1,R-1$. All except
the target are present: the one at $t+1$ is outside the missing set
initially or was just restored. Descending induction proves the lemma.
\end{proof}

The complete order has $(9R-45)+37+(R-6)=10R-14$ additions.
The lower bound and actual witness basis follow from
Section~\ref{sec:lower}.

\paragraph{The seven finite heights.}
The seven finite seeds have a common row-word description. For
$R=12+2k$ with $0\le k\le6$, insert $k$ copies of $I$ between rows 7 and 8
of the following twelve-row word:
\[
\begin{array}{r|cc@{\qquad}r|cc}
r&H_r&V_r&r&H_r&V_r\\\hline
0&\bits{3fe}&\bits{407}&6&\bits{07c}&\bits{707}\\
1&\bits{3fe}&\bits{00f}&7&\bits{0f8}&\bits{60f}\\
2&\bits{3f8}&\bits{40f}&8&\bits{0f8}&\bits{707}\\
3&\bits{1f8}&\bits{60f}&9&\bits{07d}&\bits{780}\\
4&\bits{0f8}&\bits{707}&10&\bits{07f}&\bits{701}\\
5&\bits{07c}&\bits{783}&11&\bits{2ff}&\bits{000}\\
\end{array}
\]
The $20$-row member has four repeated copies, so inserting at cut 15 in
the uniform construction continues the same seed pattern. This describes
the seeds only; the finite addition orders are checked individually.

For each height in Table~\ref{tab:11finite}, the support supplies an
explicit seed $S$ and an ordered list $(e_i,C_i)$. Write
$G_0=S$ and $G_i=G_{i-1}\cup\{e_i\}$. Each certificate satisfies
\[
\begin{gathered}
 q=10R-14,\qquad |E(S)|=11R+3,\qquad e_i\notin E(G_{i-1}),\\
 \deg_{C_i}(v)=2\quad\text{for every vertex }v,\\
 C_i\text{ is connected},\qquad
 E(C_i)\setminus E(G_{i-1})=\{e_i\},\qquad G_q=\G_{R,11}.
\end{gathered}
\]
All listed edges are unit grid edges. Thus each $C_i$ is one simple
spanning Hamilton cycle, rather than a union of shorter cycles, and
its target is the only edge not yet present. The seed is connected
and has degree one at $(0,0)$, proving initial Hamilton-freeness.
These are finite positive certificates of complete orders, not
searches over possible competing seeds. Their exact predicates and
edge lists are specified in Appendix~\ref{app:data} and the support.
The support directory \texttt{mathematics/} contains the finite input
index \texttt{WIDTH11\_FINITE\_CASES.json} and the claim-to-certificate
binding \texttt{HEIGHT12\_CLAIM\_BINDING.md}.

\begin{table}[ht]
\centering
\begin{tabular}{r|rrr}
\toprule
$R$ & Seed edges & Restorations & Final grid edges\\
\midrule
12&135&106&241\\
14&157&126&283\\
16&179&146&325\\
18&201&166&367\\
20&223&186&409\\
22&245&206&451\\
24&267&226&493\\
\bottomrule
\end{tabular}
\caption{Finite width-eleven orders below the uniform construction.
Each order has $10R-14$ witnesses. Their triangular independence
and the common upper bound on the Hamilton span make them a basis.}
\label{tab:11finite}
\end{table}

The general lower bound gives equality in every row of the table;
the chronological basis conclusion follows from the same witnesses.
Every even integer $R\ge12$ is either one of these seven heights or
has the form $26+2k$ with $k\ge0$. The finite orders and the preceding
uniform construction therefore exhaust the width-eleven claim of
Theorem~\ref{thm:main}. No extrapolation from finite examples is used.

\paragraph{Worked height $R=28$.}
The prefix has 143 additions. The two exceptional blocks operate on
pairs beginning at rows 16 and 18. The regular block then operates at
20 and 22, giving 64 block additions in total. After the 37-entry
suffix only $h(t,0)$ for $1\le t\le22$ are missing. Restoring these
in order $22,21,\ldots,1$ gives $143+64+37+22=266$ additions.
Together with the 311 seed edges this is all 577 host edges.

%% file: width8.tex
\section{Eight rows and every odd width}\label{sec:8}
For even $n\ge8$ specialize the published even-grid theorem
\cite{even}, including its actual witness basis. We construct the
odd-width branch for every $n\ge9$.

\subsection{The seed and its edge schedule}
Define $C_n$ by Table~\ref{tab:8seed}. Intervals are integer column
ranges, empty if their lower end exceeds their upper end. The listed
$C_9$ is a connected two-regular spanning graph. It crosses the cut
after column 3 in every row. Subdividing those eight edges through two
new columns gives exactly the table at width $n+2$. Thus $C_n$ is a
Hamilton cycle for every odd $n\ge9$.
\begin{table}[ht]
\centering
\begin{tabular}{cll}\toprule
row $i$&$j$ with $h(i,j)\in C_n$&$j$ with $v(i,j)\in C_n$\\\midrule
0&$[0,n-2]$&$\{0,n-1\}$\\
1&$\{1\}\cup[3,n-2]$&$\{0,1,2,3\}$\\
2&$[3,n-2]$&$\{0,1,2,n-1\}$\\
3&$[3,n-3]$&$\{0,1,2,3,n-2,n-1\}$\\
4&$[3,n-4]$&$\{0,1,2,n-3,n-2,n-1\}$\\
5&$\{0\}\cup[2,n-5]$&$\{n-4,n-3,n-2,n-1\}$\\
6&$[0,n-5]$&$\{0,n-3,n-2,n-1\}$\\
7&$[0,n-4]\cup\{n-2\}$&---\\\bottomrule
\end{tabular}
\caption{The odd-width seed cycle, in ordinary grid-edge coordinates.}
\label{tab:8seed}
\end{table}
Let
\[
 X=\{h(1,2),v(0,1),v(0,2),v(2,3)\},\qquad
 S_n=(C_n-\{h(0,0)\})\cup X.\tag{16}\label{eq:8seed}
\]
The four extra edges are distinct and outside $C_n$, so the seed has
$8n+3$ edges. Deleting one cycle edge leaves a spanning path, proving
connectivity. Vertex $(0,0)$ has degree one, proving Hamilton-freeness
directly. The first addition $h(0,0)$ has witness $C_n$.

Process Table~\ref{tab:8schedule} from top to bottom, in the specified
column order. In group 6 interleave the two targets for each increasing
$j$ exactly as displayed.
\begin{longtable}{rll}
\caption{The eight-row target schedule.}\label{tab:8schedule}\\
\toprule group&targets&order/range\\\midrule\endfirsthead
\toprule group&targets&order/range\\\midrule\endhead
0&$h(0,0)$&\\1&$h(2,1)$&\\2&$h(3,1)$&\\3&$h(2,2)$&\\
4&$v(1,4)$&\\5&$v(0,3)$&\\
6&$v(1,j)$, then $v(0,j-1)$&$j=5,\ldots,n-1$\\
7&$v(2,j)$&$j=4,\ldots,n-2$\\
8&$h(4,1)$&\\9&$h(3,2)$&\\10&$h(5,1)$&\\11&$h(4,2)$&\\
12&$v(3,j)$&$j=4,\ldots,n-3$\\13&$v(4,3)$&\\
14&$v(4,j)$&$j=4,\ldots,n-4$\\
15&$h(4,n-3)$&\\16&$h(3,n-2)$&\\17&$h(5,n-3)$&\\
18&$h(4,n-2)$&\\19&$h(6,n-3)$&\\20&$h(5,n-4)$&\\
21&$h(5,n-2)$&\\22&$h(7,n-3)$&\\23&$h(6,n-4)$&\\
24&$v(5,j)$&$j=n-5,n-6,\ldots,0$\\
25&$h(4,0)$&\\26&$h(3,0)$&\\27&$h(2,0)$&\\28&$h(1,0)$&\\
29&$v(6,j)$&$j=n-4,n-5,\ldots,1$\\30&$h(6,n-2)$&\\\bottomrule
\end{longtable}
Comparison with the seed shows every missing edge exactly once.
There are 22 horizontal additions; the seven vertical-row counts are
$n-4,n-4,n-5,n-6,n-6,n-4,n-4$. The total is $7n-11$, the difference
between the host's $15n-8$ edges and the seed's $8n+3$.

\subsection{A finite atlas and why it covers all widths}
There are 32 target \emph{roles}: 25 fixed-position targets and seven
sweeps, since group 6 has two roles. The atlas contains 122 source
cycles, each on eight rows and a specified odd width $m$. A record
lists its role, source target column $j$, at most two disjoint
two-column strips, their active row ports, and a domain of extra
copy counts $a,b\ge0$. An absent strip has count zero. Each selected
strip is a same-port spanning path cover; the rotated version of
Lemma~\ref{lem:substitute} therefore preserves a Hamilton cycle.

The expanded width is $n=m+2a+2b$. According to whether the target
lies to the left, between, or to the right of the insertion sites,
its column is respectively
\[
 c=j,\qquad c=j+2a,\qquad c=j+2(a+b).\tag{17}\label{eq:8parameters}
\]
At a tile boundary the record specifies the target image, including
any required last-copy choice. An arbitrary copy of the target edge
cannot be substituted for that image.
Every expanded witness edge has an affine column expression in $a,b$
and, inside a repeated strip, a local index $0\le t\le a$ or
$0\le t\le b$. Its row and direction are unchanged. The support
lists all 11,856 such edge families explicitly.

\begin{lemma}[Edges of a repeated tile]\label{lem:tileedges}
Suppose a source tile occupies columns $p,p+1$ and is replaced by
$k+1$ copies of its same-port path cover. Orient horizontal edges to
the right, so that $h(i,j)$ starts in column $j$; index $v(i,j)$ by
its column $j$. A source edge based before $p$ keeps its column.
An edge based in $p$ or $p+1$ gives the edges based at $j+2t$,
$0\le t\le k$. An edge based after $p+1$ moves by $2k$.
For two ordered tiles, apply this rule successively; the second tile
and its exterior acquire the translation from the first.
\end{lemma}
\begin{proof}
The incoming left interface stays fixed. Each copy has the source
tile's internal edges. An outgoing horizontal edge based at $p+1$
joins consecutive copies when $t<k$ and joins the translated right
exterior when $t=k$. The same-row port pairing makes these exactly
the required interfaces. All other edges belong to the unchanged
left or translated right exterior. These cases partition the source
edges and exhaust the expanded graph, including $k=0$. The rule
describes the whole witness; the target itself must use the image
specified by its record, including any required last-copy choice.
\end{proof}

\begin{lemma}[Finite atlas properties]\label{lem:atlas}
The atlas has the following properties.
\begin{enumerate}[label=(\roman*),nosep]
\item Every source is a connected simple spanning cycle containing
its target. Its selected strips are actual disjoint same-port
spanning path covers.
\item On its copy domain, every expanded edge is in the seed or the
preceding schedule, except possibly the current target; that target
is in the witness.
\item Every fixed role at every odd $n\ge15$, and every admissible
sweep column at such a width, has a record and copy pair satisfying
\eqref{eq:8parameters}.
\end{enumerate}
\end{lemma}

We describe the finite assertions behind this lemma so that its
unbounded quantifier does not rest on testing many widths. For (ii),
available columns in a row and direction are unions of closed affine
intervals read from the seed and the schedule prefix. A violating edge
must lie outside every interval. Choose a side of each interval;
this gives finitely many systems of linear inequalities. Each retained
certificate takes a nonnegative rational combination to obtain an
impossible constant inequality, excluding real and hence integer
solutions. Local-copy bounds are included. Exhaustive side choices
give 42,137 certified leaves. A feasible relaxation is not accepted
as a proof. Lemma~\ref{lem:tileedges} gives the physical edge families; the finite
catalogue comparison identifies them with the listed affine expressions.

\paragraph{A complete availability check.}
Record 108 has $a=0$, $n=15+2b$ and target $v(3,8)$.
One actual edge family in its copied strip is
$h(3,10+2t)$, where $b\ge0$ and $0\le t\le b$.
The seed already contains every $h(3,x)$ with $3\le x\le n-3=12+2b$.
Here is the entire exclusion of unsupported copies of this family.
If $10+2t<3$, integrality gives $2t\le-8$; adding twice
$-t\le0$ gives $0\le-8$. If $10+2t>12+2b$, integrality gives
$2b-2t\le-3$; adding twice $t-b\le0$ gives $0\le-3$.
Both branches are impossible. In each case, weight 1 on the integrality
inequality and weight 2 on the bound give nonnegative rational certificate
weights whose variable coefficients cancel exactly. This proves availability for every copy of that family, not a
sample of copy counts. It cannot be the current target, since it is
horizontal and the target is vertical. Other families use the same
principle with the full union of seed and preceding-schedule intervals;
every possible side choice must be excluded. The two explicit leaves
and their source-family identity are retained in the support.

For (iii), put $d=n-c$. Since $n$ is odd, $c,d$ have opposite parity.
The seven sweep lower bounds $(c,d)$, in schedule order, are
\[
 (5,1),(4,2),(4,2),(4,3),(4,4),(0,5),(1,4).\tag{18}\label{eq:8ranges}
\]
A copy domain maps to a quadrant, a fixed-$c$ ray, a fixed-$d$ ray,
or a point in one parity class. Appendix~\ref{app:coverage} lists
the two relevant classes for each sweep. Beyond the right side of
its finite box, a quadrant or fixed-$d$ ray applies; beyond its top,
a quadrant or fixed-$c$ ray applies. Every uncovered point is
therefore in that finite box. The table exhausts them, and each has
$c+d<15$. Appendix~\ref{app:fixed} prints all 25 fixed-role width rays,
including source records, copied columns and copy parameters.
Inverting their parameter equations gives nonnegative integers with
the stipulated zero-copy restrictions. These are complete lattice
and interval arguments, not finite-width sampling.

\begin{proof}[Proof of the odd eight-row construction]
For odd $n\ge15$, choose the first admissible record at every target
of Table~\ref{tab:8schedule}. Lemma~\ref{lem:atlas}(iii) guarantees a
choice, (i) gives an expanded Hamilton cycle, and (ii) places every
other edge in the preceding actual graph. The schedule shows the
target is fresh. Thus \eqref{eq:legal} holds at every step and the
explicit edge partition proves completion. Literal certificates
at widths $9,11,13$ have $52,66,80$ restorations from seeds of
$75,91,107$ edges. They use this same odd seed and exactly the order of
Table~\ref{tab:8schedule}. Thus that table is legal for every odd $n\ge9$;
the finite certificates handle $9,11,13$ and the atlas handles the tail.
Section~\ref{sec:lower} proves optimality and
the witness basis.
\end{proof}

\begin{samepage}
\paragraph{A concrete atlas use.}
For the target $v(3,8)$ at width 17, record 108 has source width 15,
source column 8, no left strip and a right strip at column 9.
Its active row ports are $\{0,3,4,5,6,7\}$. Write $L_i,R_i$ for
the exterior ports in row $i$. The actual path cover is
\[
\begin{array}{l}
L_0-(0,9)-(1,9)-(1,10)-(0,10)-R_0,\\
L_3-(3,9)-(2,9)-(2,10)-(3,10)-R_3,\\
L_i-(i,9)-(i,10)-R_i,\qquad i=4,5,6,7.
\end{array}
\]
These six disjoint paths cover all sixteen tile vertices and preserve
each row's two exterior connections. Take $a=0,b=1$:
the width becomes $15+2=17$ and the target remains in column 8.
The listed path cover replaces the strip without changing its exterior
connections. The row/direction interval checks then place every other
expanded edge in the prefix of group 12. This illustrates the distinct
roles of the path argument and the availability inequalities.

\end{samepage}

\paragraph{The actual selected basis vectors.}
The first admissible record and copy counts determine the witness
edge vector, independently of cyclic starting point or orientation.
A width-$m$ source word has $8m$ occupied edge bits; each extra
two-column copy adds 16. The expanded word has weight $8n$ and
therefore at most $8n$ distinct edges. It already contains a spanning
$8n$-edge cycle, so its graph is exactly that cycle. The vector is
the literal selected-word indicator. On the even branch the basis
is instead that of the published construction; no identity with
the odd seed or atlas is asserted.

%% file: assurance.tex
\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The results concern ordinary Hamilton-cycle weak saturation on
exactly the domains of Theorem~\ref{thm:main}. The explicit
left-boundary closure supplies the width-eleven conclusion; it
does not supply optimal starting seeds at other widths.
No height bound is asserted to be least.
Further fixed odd widths and a common construction for all sufficiently
large grids with an even side remain separate questions. Stronger
structural properties of earlier seeds are retained for verification,
but are not premises here.

\paragraph{Research standard, status and verification.}
Preparation and assurance reporting follow AIM-R v2.6 \cite{aimr}.
The principal mathematical results have established status under its
mechanical-verification route at their stated scopes. Parameterized
formal proofs cover the odd eight-row tail and the uniform eleven-
and thirteen-column constructions, including graph availability,
complete orders, minima and actual chronological witness bases.
Smaller boundary grids use exact literal certificates; the even
eight-row branch uses the published even-grid theorem. This combined
route is distinguished from a single formal theorem covering every
branch. The exact predicates, checked statements and paper-to-model
map are in the accompanying support. The general mechanisms and
finite completeness arguments are given here. Routine execution
records are subordinate in the Verification and Reproducibility
Report, Version 2.

\paragraph{AI assistance and human responsibility.}
GPT and Codex systems assisted with the mathematics, programming,
formalization and writing. Claude (Anthropic) and ChatGPT (OpenAI) provided
adversarial AI review of earlier drafts and affected proof components;
the accompanying report records its scope. Robert Barritz directed the research and arranged verification
and review. Robert Barritz retains
release and correction responsibility. No
qualified human mathematical examination of these proofs is recorded.
Mechanical verification and AI assessment are distinct from human
specialist peer review. Fresh-context AI examinations assessed the manuscript and the affected
width-eleven extension for specialist understandability. The report
records their scope and exposure.

\paragraph{Tool and Computational Resource Disclosure.}
Python exact integer/rational arithmetic supports finite graphs,
affine certificates and binary linear algebra. Lean 4.19.0 with a
pinned Mathlib environment checks formal arguments; the retained
axiom audits use only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Some finite witnesses were discovered with
optimization solvers. The proof and its replay use the resulting
explicit cycles, not a solver or a search's success. The report
distinguishes newly executed checks from carried evidence and gives
dependency pins, bounded reproduction routes and resource requirements.

\paragraph{Support, rights and corrections.}
The exact source, mathematical catalogues, certificates, checkers,
formal proofs and assurance record accompany this article in
\suppfile{FIXED_STRIP_HAMILTON_PUBLIC_SUPPORT_V2.zip}, starting with
\suppfile{START_HERE.md}. The subordinate report is
\suppfile{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}.
Original material is offered under CC0 1.0; third-party material
retains its rights. Reports should identify the affected statement
and edition and may be sent through
\url{https://tally.so/r/XxVr7O}. Released versions will be preserved
and substantive corrections linked to the editions they affect,
under the AIM-R correction process. Repository deposition,
mathematical assurance and specialist review remain distinct.

%% file: finite_data.tex
\section{Finite mathematical objects and predicates}\label{app:data}
The finite premises are positive, explicitly listed graphs, cycles,
targets, paths and word identities. They do not enumerate all Hamilton
cycles of any host. The support's decoded catalogue presents ordinary
vertex and edge coordinates alongside compact masks.

An edge is an unordered pair of adjacent vertices. A tour lists every
host vertex once and implicitly returns from its last vertex to its
first. A cycle given as an edge set must be connected and two-regular
on all host vertices: degree checks alone would allow disjoint cycles.
At eight rows, vertex $(i,j)$ has number $in+j$, and mask positions
are the lexicographically sorted endpoint pairs $(u,v)$ with $u<v$.
Row-word masks instead use the horizontal/vertical convention of
Section~\ref{sec:substitution}. Coordinate transport between the two
formats is explicit.

For each finite record $(W,e,C,W')$ the predicates are:
\begin{enumerate}[label=\arabic*.,nosep]
\item $W,W'$ decode to host subgraphs, $e$ is a host edge absent from
$W$, and $W'=W\cup\{e\}$ edge for edge.
\item $C$ is simple, connected and spanning, contains $e$, and
$E(C)\setminus E(W)=\{e\}$.
\item At each used cut the ports are exactly the actual crossing
edges; the target avoids that cut.
\item Every cover consists of disjoint paths through all inserted
vertices, has exactly the same-column endpoint pairs stated, has
no closed component, and lies in the available strip with attachments.
\end{enumerate}
Sequential records have matching before/after graphs. Stage endpoints
are compared as edge sets, not inferred from counts.

At width thirteen the universe is exactly the 296 records of $G$ and
the two activation witnesses of $J$, with the 322 cut uses of
Table~\ref{tab:13ports}. The four cores, three bridges, six relocations
and full final word are finite comparisons. Lemmas~\ref{lem:substitute}
and~\ref{lem:word} extend them to all copy counts.

At width eleven the catalogue specifies 87 initial witnesses, two
activation witnesses, three connecting additions, the ordered 45-entry
prefix tail, two exceptional sixteen-entry blocks, the regular
sixteen-entry block, and the 37-entry suffix. A shared reference may
serve several roles, whose cuts remain separately labelled. The ten
regular-block incoming covers and the 31 suffix profiles are explicit.
Prefix containment uses \eqref{eq:11activation} and its active-band
form, not graph size alone. The three-row transition and its word
identity prove every block boundary; the suffix proves the exact
seam-only state. The seven finite certificates at
$R=12,14,16,18,20,22,24$ are checked as complete orders, using the
physical cycle and chronological graph predicates above. The finite
use list is exactly Table~\ref{tab:11finite}; no parameter in this
range is omitted. The remaining unbounded boundary argument is the
explicit proof of Lemma~\ref{lem:seam}.

At eight rows, all 122 records, 127 tile uses, 11,856 affine edge
families and 32 roles are retained. A tile is checked on its actual
grid, rather than only by an abstract port pairing. Domains include
nonnegativity, lower bounds and forced zero counts. Every support
leaf has an exact nonnegative-combination certificate, and the side
choices exhaust interval complements. Parameter inversion and the
parity table cover every schedule position at odd $n\ge15$.
The $9,11,13$ certificates have ranks $52,66,80$ for their actual
chronological witness lists in standard coordinates. The matching
full-span upper bound is Lemma~\ref{lem:constraints}. The even branch
specializes \cite[Theorem~1.1]{even}.

%% file: atlas_coverage.tex
\section{The fourteen sweep coverage classes}\label{app:coverage}
Here $d=n-c$. All sets below are restricted to the displayed parity of $c$
and the opposite parity of $d$, within the lower bounds in (18).
A pair $(u,v)$ in column Q means the quadrant $c\ge u,d\ge v$.
In column C it means the ray $c=u,d\ge v$; in column D it means
$d=u,c\ge v$. The displayed Q, C and D sets alone leave exactly the
points in the last column uncovered. The catalogue's additional isolated
points add no coverage inside this domain. Every listed exception has $c+d<15$.
The bounding-box argument in Section~\ref{sec:8} makes this an exhaustive
unbounded coverage test. The full support table also retains its exact
finite boxes and the record giving each set.
\small
\begin{longtable}{p{1.3cm}cp{1.7cm}p{3.1cm}p{3.1cm}p{3.0cm}}
\toprule target&$c\bmod2$&Q&C&D&uncovered\\\midrule\endfirsthead
\toprule target&$c\bmod2$&Q&C&D&uncovered\\\midrule\endhead
$v(1,c)$&0&$(8,7)$&$(6,7)$, $(8,7)$&$(5,8)$, $(3,8)$, $(1,10)$, $(7,8)$&$(6,1)$, $(6,3)$, $(6,5)$, $(8,1)$\\
$v(1,c)$&1&$(9,8)$&$(5,8)$, $(7,8)$, $(9,8)$&$(4,9)$, $(2,9)$, $(6,9)$, $(8,9)$&$(5,2)$, $(5,4)$, $(5,6)$, $(7,2)$, $(7,4)$, $(7,6)$\\
$v(0,c)$&0&$(6,9)$&$(4,9)$, $(6,9)$&$(7,6)$, $(5,6)$, $(3,8)$, $(9,6)$&$(4,3)$, $(4,5)$, $(4,7)$, $(6,3)$\\
$v(0,c)$&1&$(7,8)$&$(5,8)$, $(7,8)$&$(6,7)$, $(4,9)$, $(2,9)$, $(8,7)$&$(5,2)$, $(5,4)$, $(5,6)$, $(7,2)$, $(7,4)$\\
$v(2,c)$&0&$(6,7)$&$(4,7)$, $(6,7)$&$(7,6)$, $(5,6)$, $(3,8)$&$(4,3)$, $(4,5)$, $(6,3)$\\
$v(2,c)$&1&$(7,8)$&$(5,8)$, $(7,8)$&$(6,7)$, $(2,11)$, $(8,7)$, $(4,11)$&$(5,2)$, $(5,4)$, $(5,6)$, $(7,2)$, $(7,4)$, $(9,2)$, $(9,4)$\\
$v(3,c)$&0&$(8,7)$&$(4,7)$, $(6,7)$, $(8,7)$&$(5,8)$, $(3,8)$, $(7,8)$&$(4,3)$, $(4,5)$, $(6,3)$, $(6,5)$\\
$v(3,c)$&1&$(5,8)$&$(5,8)$&$(8,5)$, $(6,5)$, $(4,5)$&--\\
$v(4,c)$&0&$(4,9)$&$(4,9)$&$(9,4)$, $(7,4)$, $(5,4)$&--\\
$v(4,c)$&1&$(5,8)$&$(5,8)$&$(8,5)$, $(6,5)$, $(4,5)$&--\\
$v(5,c)$&0&$(4,7)$&$(4,7)$, $(2,7)$, $(0,9)$&$(5,4)$, $(7,4)$&$(0,5)$, $(0,7)$, $(2,5)$\\
$v(5,c)$&1&$(5,8)$&$(5,8)$, $(3,8)$, $(1,8)$&$(6,5)$, $(8,5)$&$(1,6)$, $(3,6)$\\
$v(6,c)$&0&$(6,5)$&$(6,5)$, $(4,5)$, $(2,7)$&$(5,6)$&$(2,5)$\\
$v(6,c)$&1&$(7,6)$&$(7,6)$, $(5,6)$, $(3,6)$, $(1,8)$&$(4,7)$, $(6,7)$&$(1,4)$, $(1,6)$, $(3,4)$, $(5,4)$\\
\bottomrule\end{longtable}\normalsize

%% file: fixed_rays.tex
\section{The twenty-five fixed-role rays}\label{app:fixed}
Every row below is an explicit one-parameter family. Use the numbered
source record at width $m$, copy its two indicated columns $b$ extra
times, and set $a=0$. Thus $n=m+2b$, with arbitrary integer $b\ge0$.
The last column gives the translated target in the enlarged grid.
All these domains have no additional lower bound or zero-copy exclusion.
In particular every odd $n\ge15$ occurs in every row by taking
$b=(n-m)/2$. These are fixed-role families, not a claim that one record
covers every column of a sweep.
\begin{longtable}{rrrrl}
\toprule record&$m$&copied columns&$b$&target\\\midrule\endfirsthead
\toprule record&$m$&copied columns&$b$&target\\\midrule\endhead
0&11&$4,5$&$(n-11)/2$&$h(0,0)$\\
1&11&$4,5$&$(n-11)/2$&$h(2,1)$\\
2&11&$4,5$&$(n-11)/2$&$h(3,1)$\\
3&11&$4,5$&$(n-11)/2$&$h(2,2)$\\
4&11&$5,6$&$(n-11)/2$&$v(1,4)$\\
5&11&$5,6$&$(n-11)/2$&$v(0,3)$\\
36&11&$4,5$&$(n-11)/2$&$h(4,1)$\\
37&11&$4,5$&$(n-11)/2$&$h(3,2)$\\
38&11&$4,5$&$(n-11)/2$&$h(5,1)$\\
39&9&$3,4$&$(n-9)/2$&$h(4,2)$\\
49&11&$5,6$&$(n-11)/2$&$v(4,3)$\\
58&9&$1,2$&$(n-9)/2$&$h(4,n-3)$\\
59&9&$1,2$&$(n-9)/2$&$h(3,n-2)$\\
60&9&$1,2$&$(n-9)/2$&$h(5,n-3)$\\
61&9&$1,2$&$(n-9)/2$&$h(4,n-2)$\\
62&9&$1,2$&$(n-9)/2$&$h(6,n-3)$\\
63&9&$1,2$&$(n-9)/2$&$h(5,n-4)$\\
64&9&$1,2$&$(n-9)/2$&$h(5,n-2)$\\
65&9&$1,2$&$(n-9)/2$&$h(7,n-3)$\\
66&9&$1,2$&$(n-9)/2$&$h(6,n-4)$\\
78&9&$3,4$&$(n-9)/2$&$h(4,0)$\\
79&9&$3,4$&$(n-9)/2$&$h(3,0)$\\
80&9&$3,4$&$(n-9)/2$&$h(2,0)$\\
81&9&$2,3$&$(n-9)/2$&$h(1,0)$\\
93&9&$3,4$&$(n-9)/2$&$h(6,n-2)$\\
\bottomrule
\end{longtable}